\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.44in,textheight=9.36in,top=.80in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,booktabs,mathtools}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Shifted primes with few prime factors},
 pdfsubject={Local laws for the number of factors and a coupling after deleting a fixed number of primes}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf1}

\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries Shifted primes with few prime factors\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\newcommand{\SG}{\mathfrak S}
\newcommand{\pp}{\mathcal P}
\newcommand{\ok}{\mathcal G}
\newcommand{\bad}{\mathcal B}
\newcommand{\Fail}{\bot}
\newcommand{\mass}{M_k}
\begin{abstract}
For how many primes \(p\le x\) does \(p+2\) have exactly \(k\)
prime factors, counting repetitions? For \(k=1\) this asks
for the number of twin prime pairs. We require \(k\to\infty\)
but allow arbitrarily slow growth. Using Hughes's cofactor
theorem, we prove that for \(k=o(\log\log x)\) the count is
asymptotic to
\[
       2C_2\,\frac{x}{(\log x)^2}
              \frac{(\log\log x)^{k-1}}{(k-1)!},
\]
where \(C_2\) is the twin prime constant.

Now list the integers \(m\) in \((x,2x]\) with \(k\) prime
factors. Only a vanishing fraction have \(m-2\) prime.
Draw one integer uniformly from the full list and one uniformly
from this small sublist. We give a deterministic rule for
hiding a fixed number of factors in either draw. We prove that
the draws can be coordinated so that, with probability tending
to one, the lists of remaining prime factors agree exactly,
including the largest prime factor of each integer. We give a sharp asymptotic for the least probability of
a failed match under this rule. Among successful deletions,
testing whether the remaining product is even distinguishes
the two samples as well to first order as any test of the
remaining factors.
\end{abstract}

\section{How few factors?}

Add two to a prime and count the prime factors of the result,
including repetitions. For example, \(43+2=3\cdot3\cdot5\)
gives three. Asking for just one factor amounts to counting
twin primes. We ask what happens when the required count \(k\)
is allowed to grow, however slowly, as we count primes up to \(x\).

Hughes \cite[Corollary~11]{hughes} gives an asymptotic count
when \(k/\log\log x\) tends to a constant strictly between
zero and three. What if the ratio tends to zero? We give an
asymptotic as long as \(k\) itself tends to infinity.
For example, \(k=\lfloor\log\log\log\log x\rfloor\) is allowed.

Let \(\Omega(m)\) count prime factors with repetitions.
Write \(L=\log x,\ y=\log\log x\) with natural logarithms, and put
\(C_2=\prod_{\ell>2}(1-1/(\ell-1)^2)\), where \(\ell\) runs over
primes. We use the second estimate of Hughes \cite[Theorem~12]{hughes}
as an external input throughout the prime comparisons. We state the
precise form in Section~\ref{input}.

\begin{theorem}\label{headline}
If \(k=k(x)\to\infty\) and \(k=o(y)\), then
\begin{equation}\label{primecount}
     \#\{p\le x:p\text{ prime},\ \Omega(p+2)=k\}
        \sim 2C_2\frac{x}{L^2}\frac{y^{k-1}}{(k-1)!}.
\end{equation}
The same asymptotic holds on counting distinct prime factors, or
on requiring \(p+2\) to be squarefree with \(k\) prime factors.
\end{theorem}

The difficulty is the rarity of the event. By Stirling's formula
the proportion of primes predicted in \eqref{primecount} is
\(L^{-1+o(1)}\). An estimate that misses only a fraction
\(L^{-1/2}\) of all primes could miss every prime we want to
count. Our error will be small relative to the count itself.
The condition \(k\to\infty\) matters. Our estimate gives no
asymptotic for a fixed \(k\), in particular for twin primes.

\subsection{Can the factorization give away how we sampled?}

We can count shifted primes by making a list of integers
\(m\) with \(\Omega(m)=k\) and keeping just those for which
\(m-2\) is prime. On \((x,2x]\) the fraction that survive is
asymptotic to \(2C_2/\log x\), by \eqref{unifcount} and
\eqref{ordinarycount} below.

Choose \(m\) uniformly either from the full list or from the
survivors. Given its prime factors, an observer can multiply
them and test whether \(m-2\) is prime. A positive answer is
certain for the survivors and rare for the full list. What
if we hide a fixed number of factors?

We measure the observer's advantage by the \emph{total variation
distance}, the largest absolute difference between the two
probabilities of a yes answer to the same test. The observer
will even be told a size interval, called a \emph{band}, for
each hidden prime.

\begin{theorem}\label{coupling}
In the range of Theorem~\ref{headline} there are a fixed integer
\(K\) and a deterministic rule depending on \(x\), common to both
experiments and independent of \(k\). The rule reports failure or
deletes exactly \(K\) distinct prime factors, each occurring once.
It reports the product of the remaining factors (the cofactor)
and the band of each deleted prime. The bands are
disjoint intervals set by \(x\). Both failure probabilities are \(o(1)\).
The total variation distance of the full input laws tends
to one, whereas that of the reported laws tends to zero.

In particular one can sample the two integers jointly with the
prescribed marginal laws so that, with probability \(1-o(1)\), both
deletions succeed and the remaining factorizations coincide.
Their common divisor then exceeds \(x\exp(-K L^\theta)\) for some
fixed \(0<\theta<1/2\), and contains their largest prime factor.
\end{theorem}

The draws in the last assertion can depend on each other.
For example, a report that occurs with probabilities \(0.03\)
and \(0.02\) can be assigned to both draws together with
probability \(0.02\). Doing this for every report matches all
but the total variation distance of the two laws. We must
also exclude matches in which both deletions fail.

The rule sees only the factorization and \(x\). The analytic
estimate fixes \(K\), which may be large. Since all the hidden
primes are odd, an observer who still sees \(2\) can rule out
the second experiment. An even \(m\) would make \(m-2\) even.
How much more could the observer learn from the other primes?

In Section~\ref{matching} we prove that after conditioning each
experiment on successful deletion, this one test already attains
the largest possible difference in probabilities to first order,
namely \((k-1)/(2\log\log x)\). We also determine the optimal
chance of a successful match, including the cost of running out
of primes eligible for deletion.

\subsection{Relation to earlier results}

Ford \cite[Corollary~1]{hr} gives a uniform Hardy--Ramanujan upper
bound for distinct factors of a shifted prime, after dividing out
one factor of two for odd shifts. In comparing
factorizations, Ford \cite[Theorems~1 and~2]{poisson} treats the
valuations at small primes. The recent use of selected prime factors
to leave a freely weighted cofactor occurs in the Poisson--Dirichlet
work of OpenAI \cite[Theorem~3.1]{pd}, the determinant method of
L\"u, Wang and Wu \cite[Section~4]{lww} and the cofactor estimate of
Hughes \cite{hughes}. We invoke only the last of these three results.

The full range of Hughes \cite[Corollary~11]{hughes} allows
\((k-1)/y\) to vary in a compact subset of \((0,3)\). Bansemer and Breyer \cite[Theorem~8.3, Proposition~8.5
and Remark~8.6(b)]{bb}, under their bilinear hypothesis, obtain
an asymptotic down to \(k\ge C\log\log\log x\) in their local law
and a lower bound of the right order for sufficiently large fixed
counts. They explicitly discuss the intervening slowly divergent
range. Restricting the factors is another option. Karalis and
Cleveland \cite[Theorem~1.17]{kc} count pairs using seven prescribed
small-prime ranges. The count in \eqref{primecount} includes every
factorization with the prescribed total.

Bansemer and Breyer \cite[Theorems~9.7--9.8 and Remark~9.10]{bb}
compare factorizations with a locally weighted model, including an
observation that suppresses prime identities in a bounded number of
bands. Pouly \cite[Section~9, (9.2) and Theorem~9.1]{pouly}
already deletes a bounded number of individual prime occurrences,
retains approximate logarithmic sizes and evaluates the leading
discrepancy from fully disclosed exceptional quotients. His
comparison includes modulus one. Our contribution is to control the error \emph{relative
to a rare prescribed count}, and then to remove the local weighting
in the small-count range. We call a band a singleton if it contains just one factor, counting
repetitions. To bound the number of integers with too few such bands,
we penalize each singleton inside an Euler product.
Enumerating the possible few occupied bands separately could cost
a power of \(y\), which can overwhelm an exponential saving in \(k\).

\section{A uniform comparison}\label{comparison}

The counting question and the sampling question have a common
form. Count how often \(m-2\) is prime, allowing the count
to be restricted by any test of the visible factors. Taking
the test that always returns yes will give Theorem~\ref{headline}.
Allowing all tests at once will give Theorem~\ref{coupling}.
It costs little to replace \(m-2\) by a fixed linear expression
\(dm+c\), a freedom we will use for other shifts in Section~6.

Fix integers \(d\ge1,\ c\ne0\) with \((d,c)=1\) and \(2\mid dc\).
We compare integers \(m\) with those for which \(dm+c\) is prime.
To see the local correction, write \(m=nq\) with \(q\) prime.
For \(\ell\nmid dc\), one of the \(\ell-1\) nonzero classes of \(q\)
makes \(dnq+c\) divisible by \(\ell\), unless \(\ell\mid n\).
In that case no class is forbidden, increasing the local weight by
\((\ell-1)/(\ell-2)\). This leads to
\begin{align}
 \SG&=\prod_{\ell\mid dc}\frac{\ell}{\ell-1}
       \prod_{\ell\nmid dc}\left(1-\frac1{(\ell-1)^2}\right),
          \label{sing}\\
 H_+(m)&=\prod_{\substack{\ell\mid m\\\ell\nmid dc}}
              \frac{\ell-1}{\ell-2},\qquad
 H(m)=\ind_{(m,c)=1}H_+(m).\notag
\end{align}
For instance \(d=1,c=-2\) gives \(\SG=2C_2\).
In this case \(H\) vanishes on even integers. Among the odd integers,
a multiple of \(3\) receives an extra factor of two because
\(m-2\) then automatically avoids divisibility by three.
The two kinds of correction will determine how well we can
distinguish the samples after deletion.

Let \(C_k(m)\) be any one of the indicators
\[
       \Omega(m)=k,\qquad \omega(m)=k,\qquad
       m\text{ squarefree and }\omega(m)=k ,
\]
where \(\omega\) counts distinct primes. Use zero for negative
indices. Write \(A_j=y^j/j!\) and \(M_k=xA_{k-1}/L\).
Lemma~\ref{ordinary} will show that \(M_k\) is the leading
count of integers meeting the factor condition when \(k=o(y)\).
We need to measure errors relative to this small population.
We use the von Mangoldt function \(\Lambda(p^e)=\log p\) for primes \(p,\ e\ge1\) and
\(\Lambda=0\) otherwise.

\begin{theorem}\label{uniform}
Fix \(1/2<\rho<1\). There exist \(K\ge1\), \(\eta>0\) and
a deletion rule \(E_x\) of the type in Theorem~\ref{coupling}
such that, uniformly for \(1\le k\le\eta y\) and all complex tests
\(|F|\le1\) on its outputs,
\begin{equation}\label{transfer}
 \left|\sum_{x<m\le2x} C_k(m)F(E_x(m))
             \big(\Lambda(dm+c)-\SG H(m)\big)\right|
                         \ll \rho^k M_k .
\end{equation}
On the failure set each of the three weights \(1,H(m),\Lambda(dm+c)\),
summed with \(C_k\), gives mass \(O(\rho^k M_k)\). Furthermore
\begin{equation}\label{unifcount}
 \#\{x<m\le2x:C_k(m)=1,\ dm+c\text{ prime}\}
 =\frac{\SG M_k}{L}\big(1+O(k/y+\rho^k)\big).
\end{equation}
Constants may depend on \(c,d,\rho\). The same parameters work
for the three choices of indicator.
\end{theorem}

For fixed \(k\) the term \(O(\rho^k)\) persists. Thus the theorem
controls the limiting relative discrepancy exponentially in \(k\)
but gives no asymptotic formula for any one fixed count. In particular
it gives no positive lower bound at \(k=1\). It does give a
positive lower bound of the predicted order for every sufficiently
large fixed \(k\), with an ineffective threshold.

\section{The cofactor estimate and the deletion rule}\label{input}

We want to hide primes whose values we can vary freely while
holding the report fixed. To do so we group primes into disjoint
intervals, called bands. Whenever just one factor lies in a band,
replacing it by any other prime in that band leaves the number
of factors there unchanged. Hughes's estimate lets us average
over the possible replacements, keeping the remaining product
fixed.

Put \(X=dx,\ L_0=\log X\). Fix \(b\ge2,\ 0<\theta<1/2\) and
\(0<\kappa<\min(\theta,(1-2\theta)/3)\). Use the prime intervals
of Hughes \cite[Section~2]{hughes},
\[
 w_i=(8b)^{i-1}L_0^\kappa,\qquad
 \pp_i=\{\ell:e^{w_i}<\ell\le e^{bw_i},\ \ell\text{ prime}\},
                 \qquad bw_i\le L_0^\theta .
\]
Let \(B_x\) be their number and \(V_i=\sum_{\ell\in\pp_i}1/\ell\).
By Mertens' theorem and a geometric sum of errors,
\begin{equation}\label{fraction}
 B_x=\frac{(\theta-\kappa)y}{\log(8b)}+O(1),\quad
 V_i=\log b+O(1/w_i),\quad
 \sum_i V_i=\gamma y+O(1),\quad
 \gamma=\frac{(\theta-\kappa)\log b}{\log(8b)}.
\end{equation}
Choose \(\theta\) close to \(1/2\), then \(\kappa\) small and
\(b\) large, so \(1-\gamma<\rho\). These choices precede that of \(K\).

For a set \(T\) of band indices, let \(\mathcal A_T\) consist of
the products of one prime from each band indexed by \(T\). For
\(z\ge2\) put
\[
           \Lambda_z(n)=\prod_{\ell\le z}
                \frac{\ell}{\ell-1}\ind_{\ell\nmid n}.
\]
We use the following estimate, with \(K\) the \(K_0\) there.

\begin{proposition}[Hughes {\cite[Theorem~12]{hughes}}, special case]\label{external}
For the parameters above there exist a fixed \(K\) and a fixed
\(B_0\) such that for any fixed \(B'\ge B_0\), \(z=L_0^{B'}\),
and every \(K\)-element set \(T\),
\begin{equation}\label{hughes}
   \sum_{h\ge1}\left|
       \sum_{\substack{a\in\mathcal A_T\\X<ah+c\le2X}}
            (\Lambda-\Lambda_z)(ah+c)\right|\ll X L_0^{-8}.
\end{equation}
\end{proposition}
This is the second estimate there with shift \(-c\), accuracy eight
and all prime weights one. The prescribed upper bound
\(\exp(L_0^{1-\kappa})\) on \(z\) holds eventually. Take
\(B'\ge\max(B_0,15)\). No extra weight depending on the entire
product \(a\) is required.

\subsection{What can be tested after deletion}

Call a band a singleton if it contributes exactly one prime factor
to \(m\), counting multiplicity. Take \(T\) to be the first \(K\)
singleton bands in increasing order. If there are fewer, report
\(\Fail\). Otherwise divide out the product \(a\) of the indicated
primes and report \(E_x(m)=(T,r)\), where \(r=m/a\).
For example, for \(K=2\) the occupancy list
\((2,1,0,1,1)\) gives \(T=\{2,4\}\). The reported cofactor still
contains both factors in band one and the factor in band five.

Here is the reason for singling out these bands. Given \(T,r\),
ask that \(r\) have no factors in \(T\) and that every unselected
band before \(\max T\) have occupancy different from one in \(r\).
These conditions are necessary and sufficient for \emph{every}
\(a\in\mathcal A_T\) to give the indicated deletion in \(ar\).
Moreover \(C_k(ar)=C_{k-K}(r)\), including the squarefree convention.
Thus the conditions and \(F(T,r)\) all go on the outside variable
\(h=dr\) in \eqref{hughes}. This is a deterministic version of
the band selection in \cite[Lemma~14]{hughes}.

Passing from \(x<m\le2x\) to \(X<dm+c\le2X\) moves only
\(O_{c,d}(1)\) integers, each with at most one successful description.
Summing \eqref{hughes} over the choices of \(T\) therefore permits
replacement by \(\Lambda_z\) on successful inputs with total error
\(O(X L_0^{-8}B_x^K+L)\).

\subsection{Evaluating the local weight}

Fix \(T,r\). Also fix all but one of the deleted primes and
denote the product of these fixed primes by \(a'\). Put \(v=dra'\). The last deleted prime \(u\)
runs through an interval \(I\) in its band with
\(X<vu+c\le2X\). All band primes exceed \(z\) for large \(x\).
If \((v,c)>1\), both weights \(\Lambda_z(vu+c)\) and \(\SG H(ra'u)\)
vanish. Otherwise each \(\ell\le z\) dividing \(vc\) excludes
no unit class, while each other prime excludes exactly one. Hence
for any fixed \(D>0\),
\begin{align}
 \sum_{\substack{u\in I\\u\ {\rm prime}}}\Lambda_z(vu+c)
   &=\pi(I)\prod_{\ell\le z}\frac{\ell}{\ell-1}
       \prod_{\substack{\ell\le z\\\ell\nmid vc}}
            \left(1-\frac1{\ell-1}\right)
             +O_D\big((X/v)L^{-D}\big). \label{bv}
\end{align}
Here \(\pi(I)\) is the number of primes in \(I\).

For details, truncate inclusion-exclusion on the forbidden classes
at adjacent odd and even orders bracketing \(\log L\).
The elementary symmetric tails of the local model are bounded by
the exponential-series tail of parameter
\(\sum_{\ell\le z}1/(\ell-1)=O(\log\log z)\), smaller than any
fixed power of \(L^{-1}\). Each squarefree modulus used in the truncation is at most
\(\exp(O((\log L)^2))\) and specifies one reduced residue.
When \(I\) contains a prime, \(X/v\gg\exp(L_0^\kappa)\).
The maximal-endpoint Bombieri--Vinogradov estimate in Ford
\cite[Theorem~3.4]{sieve} at \(3X/v\) thus pays any requested
power of \(L\) by increasing its log precision. Apply it at both
endpoints. The replacement of the logarithmic integral by \(\pi(I)\)
costs the prime number theorem error times at most
\(\prod_{2<\ell\le z}(1+1/(\ell-1))\ll\log z\).
The normalizing product is also \(O(\log z)\).
This proves \eqref{bv} even for a short intersection with a band.

The main product is exactly \eqref{sing} times \(H(ra'u)\)
truncated at \(z\). Completing it costs a relative \(O(L/z)\),
using the sum of reciprocals of primes dividing \(vcu\) above \(z\)
and the reciprocal squares of the rest. Also \(H_+(m)\ll L\)
for \(m\ll x\), by comparison with \(m/\varphi(m)\).
The errors in \eqref{bv} sum using \(\sum_{r\ll X}1/r\ll L\) and
\(\sum_{a'}1/a'\ll_{b,K}1\) for each \(T\).
Taking \(D=10\) and using \(B_x^K=L^{o(1)}\) gives the following
stronger comparison on successful deletions.
\begin{equation}\label{success}
 \sup_{|F|\le1}
 \left|\sum_{\substack{x<m\le2x\\ E_x(m)\ne\Fail}}
   C_k(m) F(E_x(m))\big(\Lambda(dm+c)-\SG H(m)\big)\right|
                               \ll xL^{-6}.
\end{equation}
This precision will let us detect even a small parity bias.

\section{Failures within a prescribed count}\label{failsec}

The comparison \eqref{success} covers every successful report.
To use it we must show that failures are rare even among
integers with the prescribed number of factors. A failure can
have many primes in the bands if they arrive in pairs, so the
quantity to control is the number of bands containing exactly
one factor.

Every integer above \(x\) with at most \(k\) distinct prime factors
has a maximal prime power divisor greater than \(x^{1/k}\).
After discarding the exceptional integers for which such a power has
exponent at least two, we can remove a prime above all the bands.
This preserves the singleton bands and leaves a cofactor to be
counted with reciprocal weight. Write \(s(n)\) for the number of singleton
bands of \(n\), using the original \(x\) throughout.

\begin{lemma}\label{penalty}
There are \(0<\lambda<\rho\) and \(\eta>0\) such that for
\(0\le j\le\eta y\),
\[
       \sum_{\substack{n\le2x\\s(n)<K}}\frac{C_j(n)H_+(n)}n
                       \ll \sqrt{j+1}\,\lambda^j A_j .
\]
\end{lemma}
\begin{proof}
For \(j=0\) the only term is one. For \(j>0\), bound the failure
indicator by \(t^{-K}t^{s(n)}\) with \(0<t<1\) fixed.
This single penalty treats all choices of the occupied bands
together. Multiply by \(r^{-j}\) and weight each counted factor by
\(r\), where \(0<r\le r_0<1/2\). Drop the size bound on \(n\),
retaining the prime cutoff \(2x\) and any squarefree restriction.

Without the penalty the three possible local generating functions
are respectively
\[
  1+H_+(\ell)\frac r{\ell-r},\qquad
  1+H_+(\ell)\frac r{\ell-1},\qquad
  1+H_+(\ell)\frac r\ell .
\]
Their product in each case is \(\ll\exp(ry)\). On band \(i\)
alone it is \(Z_i=\exp(rV_i+O_b(re^{-w_i}))\).
The penalty replaces this band factor by
\[
             Z_i-(1-t)r\sum_{\ell\in\pp_i}H_+(\ell)/\ell .
\]
Even for \(\omega\), a repeated prime in this band would prevent
a singleton. This explains why the same subtraction works in all
three cases. The ratio to \(Z_i\) is at most
\(\exp(-(1-t)rV_i(b^{-r_0}+o(1)))\), uniformly in \(i,r\).

Choose \(1-\gamma<\lambda<\rho\), then \(t,r_0\) sufficiently small
that \(1-(1-t)b^{-r_0}\gamma<\lambda\). Equation \eqref{fraction}
bounds the new product by \(O(\exp(\lambda ry))\). Take
\(r=j/(\lambda y)\) and choose \(\eta<\min(\lambda r_0,1/4)\).
The bound \(t^{-K}r^{-j}\exp(\lambda ry)\) gives the result by
Stirling's formula.
\end{proof}

\begin{proof}[Proof of the failure bounds and \eqref{transfer}]
Put \(j=k-1\). Discard integers divisible by some \(p^e\ge x^{1/k}\)
with \(e\ge2\). Their number is
\[
      \ll x^{1-1/(4k)}
             \sum_{p}\sum_{e\ge2}p^{-3e/4}\ll x^{1-1/(4k)}.
\]
Even with a factor \(O(L)\) this costs \(O_A(xL^{-A})\) for every
fixed \(A\). Every remaining \(m\) with \(C_k(m)=1\) has a prime
factor \(q\ge x^{1/k}\) of exponent one, since \(m>x\) is a product
of at most \(k\) maximal prime powers. This \(q\) exceeds every band.
Thus \(m=nq\) with \(C_j(n)=1\) and \(s(n)=s(m)\).
For upper bounds we may count all these choices.

For fixed \(n\), take \(q\le2x/n\), with \(\log(2x/n)\ge L/k\).
If \((n,c)>1\), \(dnq+c\) cannot be a large prime.
Otherwise the two forms \(q,dnq+c\) are admissible since \(2\mid dc\).
The number of forbidden classes is one at primes dividing \(dnc\)
and two elsewhere. Their singular series is precisely \(\SG H_+(n)\).
The upper-bound sieve \cite[Theorem~2.5]{sieve} bounds the prime pairs by
\[
                   \ll_{c,d} k^2 x H_+(n)/(nL^2).
\]
Allow \(O(L)\) for the logarithmic weight. Higher prime powers
of \(dm+c\) cost \(O_{c,d}(\sqrt{x}L^2)\) over the entire interval,
counting them before selecting \(q\). For the weights \(1,H(m)\)
the ordinary prime upper bound and \(H_+(nq)\le2H_+(n)\)
give \(O(kxH_+(n)/(nL))\).
Lemma~\ref{penalty} now bounds each failure mass by
\(O(k^{5/2}\lambda^{k-1}M_k)=O(\rho^kM_k)\).
The successful-input error \(xL^{-6}\) is smaller, since
\(A_j\ge1\) and \(k\le y/4\). This proves \eqref{transfer}.
\end{proof}

\section{When the local weighting disappears}\label{bias}

Our comparison still weights each integer by \(H(m)\).
For example, \(m-2\) cannot be a large prime when \(m\) is
even, so in this case \(H\) vanishes on every even integer.
Why can we replace \(H\) by one? Among integers with only
\(k=o(y)\) prime factors, even divisibility by two becomes
rare. In the lemma below the unrestricted count and the count
of odd integers have the same main term. We need the same
agreement for the full weight and the coprimality restriction.

\begin{lemma}\label{ordinary}
For \(g=1,H,H_+\) or \(\ind_{(\cdot,c)=1}\) we have
\begin{equation}\label{ordinarycount}
        \sum_{x<m\le2x}C_k(m)g(m)=M_k(1+O(k/y))
\end{equation}
for \(1\le k\le\eta y\), decreasing \(\eta\) if necessary.
The statement also holds with the sum restricted to odd integers.
\end{lemma}

\begin{proof}
Let \(D_i\) be the sum of \(C_i(n)g(n)/n\) over integers with all
prime factors at most \(2x\), including \(D_0=1\).
The product used in Lemma~\ref{penalty}, with \(g\) in place of
\(H_+\), gives
\[
                \sum_{i\ge0}D_i z^i=\exp(yz)U(z).
\]
The function \(U\) is analytic and uniformly bounded on
\(|z|\le3/4\) with \(U(0)=1\). Indeed multiplying each local factor
by \(\exp(-z/\ell)\) leaves \(1+O(\ell^{-2})\) off the fixed primes,
and \(\sum_{\ell\le2x}1/\ell=y+O(1)\).
The odd restriction simply removes one factor before this argument.
By Cauchy's estimate and \(A_{i-a}/A_i\le(i/y)^a\) we obtain
\[
                D_i=A_i(1+O(i/y)),\qquad i\le\eta y .
\]
Only \(O((i/y)A_i)\) of this sum comes from \(n>\sqrt x\).
In fact, for \(i\ge1\), splitting \(\log n\) among the exact prime
powers and dropping coprimality after the split gives
\[
 \sum_{P^+(n)\le2x} C_i(n)g(n)\frac{\log n}{n}
 \le 2\max_{0\le h<i} D_h
        \sum_{\ell\le2x}\sum_{e\ge1}\frac{e\log\ell}{\ell^e}
 \ll L A_{i-1}.
\]
Here \(P^+\) is the largest prime factor, set equal to one at \(1\).
The tail is empty for \(i=0\).

For the actual count weight by \(\log m\) and again split it
as a sum of \(e\log q\) over exact prime powers \(q^e\parallel m\).
Write \(m=nq^e\). For \(e=1,\ n\le\sqrt x\), the prime number
theorem gives
\[
      \sum_{x/n<q\le2x/n} g(q)\log q
                 =\frac xn(1+O(1/L)),
\]
since \(q>\sqrt x,\ q\nmid n\) and \(g(q)=1+O(1/q)\).
With \(j=k-1\) this part gives \(xA_j(1+O(k/y))\).
For \(n>\sqrt x\) Chebyshev's estimate and the preceding tail
bound give \(O(x(k/y)A_j)\).

For \(e\ge2\) the squarefree case has no terms. We use
\(\sum_{2\le e\le\log_2 t} e\,t^{1/e}\ll t\) for \(t\ge2\),
by separating \(e=2\). In the \(\Omega\) case the contribution
at fixed \(e\) is \(O(xD_{k-e})\) by Chebyshev. Summing over
\(2\le e\le k\) gives \(O(x(k/y)A_j)\) by geometric decay.
In the \(\omega\) case \(n\) has count \(j\) throughout.
For \(n>\sqrt x\) sum the prime-power bound first and use the
tail estimate. For \(n\le\sqrt x\) the bound
\(O((x/n)^{1/2}L^2)\) for the inner sum is \(o(x/(nL))\).
Dividing by \(L+O(1)\) proves \eqref{ordinarycount}.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{uniform} and~\ref{coupling}]
Since \(H\ge1\) on the allowed integers and vanishes elsewhere,
\[
               |H-1|=H+1-2\ind_{(\cdot,c)=1}.
\]
Lemma~\ref{ordinary} therefore bounds the cost of removing \(H\)
by \(O((k/y)M_k)\) even in the presence of any bounded test.
With \(F=1\), \eqref{transfer} first bounds the count of prime
values by \(O(M_k/L)\). Hence replacing their log weights by \(L\)
costs \(O(M_k/L)\) in the weighted sum. Removing higher prime
powers as before, we get
\begin{equation}\label{tests}
 \sup_{|F|\le1}\left|\sum_{x<m\le2x} C_k(m) F(E_x(m))
         \left(\ind_{dm+c\ {\rm prime}}-\frac{\SG}{L}\right)\right|
             \ll\frac{M_k}{L}(k/y+\rho^k).
\end{equation}
This gives \eqref{unifcount}. In the stated limiting range, division
by the two sample sizes shows that the output distance is
\(O(k/y+\rho^k)\) and failure has probability \(O(\rho^k)\)
under either law. The input distance is one minus the fraction
of the first list retained by the prime condition, hence tends to one.

To couple the experiments, allocate to each common output the
smaller of its two probabilities. Pair the leftover masses arbitrarily,
then draw inputs conditional on their respective outputs.
The probability of equal successful outputs tends to one.
The shared cofactor is greater than \(x\exp(-K L_0^\theta)\).
In Theorem~\ref{coupling} we have \(d=1,c=-2\), so \(L_0=L\).
Moreover \(\Omega(m)=k\) gives \(P^+(m)\ge m^{1/k}>x^{1/k}\).
Thus every successful deletion retains the largest prime for all
sufficiently large \(x\).
\end{proof}

\section{Returning to shifted primes}

\begin{proof}[Proof of Theorem~\ref{headline}]
Sum \eqref{unifcount} for \(d=1,c=-2\) on successive dyadic
intervals below \(x\), down to \(x/L^4\). At most \(2x/L^4\)
integers and a bounded endpoint correction are lost. The logarithm
changes by \(O(y)\) on this range, so all the powers of the
iterated logarithm with exponent \(k-1\) change by a relative
\(o(1)\). The error is uniform since \(k\to\infty,\ k=o(y)\).
Summing the interval lengths proves \eqref{primecount}.
\end{proof}

We can now join the two ranges described in Section~1.
The constant in Hughes's formula varies with the ratio
\((k-1)/y\). Its value at zero must agree with the constant
in Theorem~\ref{headline}. To see this, write
\(\alpha=(k-1)/y\) and
\[
 G(z)=2^{1-z}\prod_{\ell>2}
 \left(1-\frac z\ell\right)^{-1}
 \left(1-\frac1\ell\right)^z
 \left(1-\frac{1-z}{(\ell-1)^2}\right).
\]
For every fixed \(0<\epsilon<3\), the count with multiplicity satisfies
\[
 \#\{p\le x:\Omega(p+2)=k\}
 \sim \frac{x}{L^2}\frac{y^{k-1}}{(k-1)!}
                         \frac{G(\alpha)}{\Gamma(1+\alpha)}
 \quad(k\to\infty,\ 0\le\alpha\le3-\epsilon).
\]
Indeed on any subsequence where \(\alpha\) tends to a positive
limit use Hughes \cite[Corollary~11]{hughes}. At limit zero use
Theorem~\ref{headline} and \(G(0)=2C_2\), by local uniform
convergence near zero. Compactness gives the assertion.

\subsection{Other shifts}

For fixed even \(h\ne0\), use \(d=1,c=-h\) in the same argument
and replace \(2C_2\) by \(\SG\). For odd \(h\) the factor two in
\(p+h\) is compulsory apart from \(p=2\). With \(d=2,c=-h\) and
the same small-count range, put \(N=x y^{k-1}/(L^2(k-1)!)\).
Then, counting primes \(p\le x\) with \(p+h>0\),
\[
\begin{array}{ll}
 \#\{\Omega(p+h)=k+1\} &\sim \SG N/2,\\
 \#\{\omega(p+h)=k+1,\ p+h\text{ squarefree}\}&\sim \SG N/2,\\
 \#\{\omega(p+h)=k+1\}&\sim \SG N .
\end{array}
\]
For the first two use \(m=(p+h)/2\) through \((x+h)/2\).
For the squarefree test we also need \(m\) odd. An even squarefree
\(m=2n\) with \(k\) prime factors has \(n\) squarefree with \(k-1\)
prime factors and \(4n-h\) prime. Applying \eqref{unifcount} with
\(d=4, c=-h\) and count \(k-1\), then summing dyadically, bounds
these exceptions by \(O((k/y)N)\).

For the third write \(m=2^e n\) with \(n\) odd and
\(\omega(n)=k\). For each fixed \(e\), use \(d=2^{e+1}\)
and \(c=-h\) on the odd integers \(n\). The singular series is
unchanged. This gives \(\SG N/2^{e+1}\) asymptotically.
We justify summation without needing any uniformity in Hughes
as \(d\) varies. For the full dyad of \(m\)'s use the indicator
\(\omega(m_{\rm odd})=k\) in \eqref{transfer}, where \(m_{\rm odd}\)
is the odd part. The successful-input proof is unchanged, since
all deleted primes are odd. In Lemma~\ref{penalty} the factor at two
is now \(\sum_{e\ge0}2^{-e}=2\). In the failure bound use
\(x^{1/(k+1)}\), since there are at most \(k+1\) distinct primes.
Thus \eqref{transfer} still holds. Apply it to the test for
\(2^E\mid m\) on successful inputs for fixed \(E\), bounding
failures separately. The model mass is
\(O(2^{-E}M_k)+o(M_k)\), by writing \(m=2^e n\) as above and using
Lemma~\ref{ordinary} on odd \(n\) down to \(\sqrt{x}\), since
\(H(2)=1\). Larger exponents cost \(O(\sqrt x L)\) by direct
counting. This gives the same geometric tail after division by the
logarithmic prime weight and dyadic summation. Now let \(E\to\infty\).

\section{How often can the two reports match?}\label{matching}

We now fix the rule of Section~\ref{input}, including its bands and \(K\).
Throughout this section \(k\to\infty\) and \(k=o(y)\).
The first sample is uniform on the integers \(x<m\le2x\) with
\(C_k(m)=1\). The second is uniform on the sublist for which \(dm+c\)
is prime. Write \(U,P\) for their laws, \(D\) for the event of fewer
than \(K\) singleton bands and \(G\) for its complement.
Let \(\Delta\) be the least probability, over all ways to draw the
two samples jointly, of \emph{failing to get two identical successful
reports}. Two failures count as a loss.

The first cost is too few singleton bands. Setting aside a large
prime above all the bands leaves \(j=k-1\) factors. The bands have
a fraction \(\gamma\) of the reciprocal prime mass in the limit,
by \eqref{fraction}. This suggests a binomial count. The second
cost comes from the small primes that remain visible. With
\(\alpha=j/y\), a fixed prime \(\ell\) divides a proportion
asymptotic to \(r_\ell\alpha\) of successful inputs in the first
sample. Put
\[
 B_j^*=\Pr\{\operatorname{Bin}(j,\gamma)<K\},\qquad
 r_\ell=
 \begin{cases}
  1/(\ell-1)&\text{for unrestricted \(\omega\)},\\
  1/\ell&\text{for \(\Omega\) or squarefree inputs}.
 \end{cases}
\]
Put
\begin{equation}\label{biasconst}
 A=\sum_{\ell\mid c}r_\ell,\qquad
 B=\sum_{\ell\nmid dc}\frac{r_\ell}{\ell-2},\qquad
 \Xi=\max(A,B).
\end{equation}
The first sum measures the loss from factors forbidden by
the prime condition. The second measures the gain from
primes \(\ell\nmid dc\) dividing the input. It converges,
and \(B>0\). At shift two the loss includes every even
integer, while the gain includes the extra weight on odd
multiples of three from Section~\ref{comparison}.
Normalizing the two samples to total mass one must balance
the gains and losses. We will see why the larger of their
two leading constants determines the result.

\begin{theorem}\label{optimal}
For each of the three counting conventions and every fixed \(d,c\)
as in Theorem~\ref{uniform}, if \(k\to\infty,\ k=o(y)\), then
\begin{equation}\label{sharp}
          \Delta\sim B_j^*+\Xi\alpha .
\end{equation}
Condition each sample on success separately. The total variation
distance of the resulting report laws is asymptotic to \(\Xi\alpha\).
Both assertions hold also if successful reports reveal only the
cofactor, omitting the band indices.

For \(d=1,c=-2\), parity is an asymptotically optimal test on
successful reports. In particular, for the multiplicity count in
Theorem~\ref{coupling},
\[
       \Delta\sim\Pr\{\operatorname{Bin}(k-1,\gamma)<K\}
                            +\frac{k-1}{2\log\log x}.
\]
The second term doubles for unrestricted \(\omega\).
\end{theorem}

The optimization concerns how the samples are coupled for this rule.
Another rule could use a different number of deletions. We first count the failures in each population, then
measure the bias that remains on success.

\subsection{A model that counts collisions}\label{occupancy}

Throw \(j\) balls independently. Each ball misses all \(B_x\) boxes
with probability \(1-\gamma\), and otherwise lands in one uniformly
chosen box.
Write \(R_j\) for the probability that fewer than \(K\) boxes
contain exactly one ball. The balls correspond to the factors left
after separating one large prime, and the boxes to the bands.
The binomial tail \(B_j^*\) is the chance that fewer than \(K\)
balls land inside. If \(K=2\) and exactly two balls land inside,
deletion can still fail. It fails if they share a box. We therefore
need to justify using \(B_j^*\) in \eqref{sharp}.

\begin{lemma}\label{failuremass}
For \(g=1,H,H_+\), or the indicator of coprimality to a fixed
positive integer, we have
\begin{equation}\label{rare}
      \sum_{\substack{x<m\le2x\\m\in D}} C_k(m)g(m)
              = M_k R_j\big(1+O(k/y)\big).
\end{equation}
The bands defining \(D\) are held fixed as \(m\) varies.
\end{lemma}

\begin{proof}
Write \(W\) for the reciprocal sum of primes through \(2x\) outside
the bands, so \(W=(1-\gamma)y+O(1)\).
We now restrict the harmonic masses of Section~\ref{bias} to failures. Write
\[
        D_i(g)=\sum_{\substack{P^+(n)\le2x\\s(n)<K}}
                              \frac{C_i(n)g(n)}n .
\]
There is no further size cutoff. To estimate a rare event to relative accuracy we will use
\begin{equation}\label{ratio}
      (W-i-C)D_{i-1}(g)\le iD_i(g),\qquad 1\le i\le k .
\end{equation}
Here \(C\) is a constant bounding the reciprocal sum of the fixed excluded primes.
Indeed adjoin an unbanded prime through \(2x\), avoiding those
exclusions and the primes already present. The count increases by one, the
singleton record is unchanged and the weight cannot decrease.
The new integer can arise in at most \(i\) ways. In particular
\(D_{i-1}(g)\ll(i/y)D_i(g)\) and
\(D_i(g)\ge a^i A_i\) for any fixed \(0<a<1-\gamma\), eventually.

\subsubsection*{Separating one factor without disturbing a band}
The calculation of Lemma~\ref{ordinary} now gives
\begin{equation}\label{dyadrare}
      \sum_{\substack{x<m\le2x\\m\in D}} C_k(m)g(m)
             =\frac xL D_j(g)\big(1+O(k/y)\big).
\end{equation}
Here are the changes that preserve the relative error. Weight by the logarithm of the part outside the bands, since removing an
unbanded prime power leaves the failure condition unchanged.
On the dyad, numbers divisible by the square of any band prime cost
\(O(xL^2\exp(-L_0^\kappa))\) even with factors \(g(m)\) and
\(\log m\), by summing \(2x/\ell^2\). On all other inputs the
unbanded log equals \(L+O(1+kL_0^\theta)=L(1+O(1/y))\).

For the harmonic tail \(n>\sqrt x\), we use the same exclusion.
Terms with a repeated band prime have total
harmonic mass
\begin{equation}\label{repeatbig}
  \ll A_{i-1}\sum_{\ell>\exp(L_0^\kappa)}\sum_{e\ge2}\ell^{-e}
    \ll A_{i-1}\exp(-L_0^\kappa),\qquad 1\le i\le k .
\end{equation}
Remove the exact prime power, drop the failure condition and use
the unrestricted harmonic bound from Lemma~\ref{ordinary} at the
lower index, which is at most \(i-1\). Since \(D_i(g)\ge a^i A_i\),
the contribution in \eqref{repeatbig} divided by \(D_i(g)\) is
\(O((i/y)a^{-i}\exp(-L_0^\kappa))=o(i/y)\), since \(i\le k=o(y)\).
On all other terms the
band log is at most \(i L_0^\theta=o(L)\), so the unbanded log
exceeds \(L/3\). Splitting that log by exact powers gives an upper
bound for its weighted sum of
\[
  2\max_{0\le a<i}D_a(g)
       \sum_{\ell\le2x}\sum_{e\ge1}e\log\ell/\ell^e
           \ll L D_{i-1}(g).
\]
Only unbanded powers were removed before enlarging this bound.
By \eqref{ratio} the tail therefore costs \(O((i/y)D_i(g))\).
For \(i=0\) it is empty.

In the dyadic log sum itself we may include all inputs when
splitting the unbanded log, since the discarded terms have the
negligible cost just proved. For \(m=nq,\ n\le\sqrt x\) the prime
\(q\) is automatically outside the bands, giving the main term
\(xD_j(g)\) with relative error \(O(k/y)\). For \(n>\sqrt x\)
use the harmonic tail. Higher powers in the multiplicity count
cost \(O(x\sum_{i<j}D_i(g))\) by Chebyshev, hence
\(O(x(k/y)D_j(g))\). For the distinct count their remaining
index is \(j\). Sum over exponents before using the tail, as in
Lemma~\ref{ordinary}, and use \(O((x/n)^{1/2}L^2)\) when
\(n\le\sqrt x\). This proves \eqref{dyadrare}.

\subsubsection*{From integers to independent trials}
All \(D_j(g)\) agree up to relative error \(O(j/y)\) with the
unweighted squarefree mass. First discard repeated primes.
For unbanded primes this costs at most
\[
      2\max_{i<j}D_i(g)\sum_\ell\sum_{e\ge2}\ell^{-e}
                 \ll (j/y)D_j(g),
\]
by removing the entire power. For band primes use \eqref{repeatbig}.
On squarefree inputs a fixed finite set of forbidden primes costs
\(O(j/y)\) relatively by the same removal argument for single primes,
since these are unbanded for large \(x\). For the excess of \(H_+\)
over one, the band primes change the product by a factor
\(1+O(j\exp(-L_0^\kappa))\). Telescope over the remaining odd
primes. Removing \(\ell\) bounds the excess by the squarefree
\(D_{j-1}(H_+)\) times \(\sum_{\ell>2}1/(\ell(\ell-2))\),
again negligible by \eqref{ratio}. This also handles \(H\), by
excluding the primes of \(c\) after weighting by \(H_+\).

Consider all ordered \(j\)-tuples of primes through \(2x\) with
fewer than \(K\) singleton bands, weighted by the reciprocal of
their product and divided by \(j!\). The resulting sum is between
the squarefree and unrestricted multiplicity masses with \(g=1\), since
an integer \(n=\prod\ell^{e_\ell}\) has additional factor
\(1/\prod_\ell e_\ell!\), equal to one on squarefree integers. The sum is a homogeneous
polynomial of degree \(j\) with nonnegative coefficients in the
weights \(W,V_1,\ldots,V_{B_x}\), divided by \(j!\).
By \eqref{fraction} these weights differ from
\((1-\gamma)y,\gamma y/B_x,\ldots,\gamma y/B_x\)
by relative \(O(1/y)\) uniformly. Replacing them costs relative
\(O(j/y)\) and gives exactly \(A_j R_j\). This proves
\eqref{rare} by \eqref{dyadrare}.
\end{proof}

\subsection{Testing failure by a second deletion}

Write \(u=U(D)\), \(p=P(D)\). Lemmas~\ref{ordinary}
and~\ref{failuremass} give \(u\sim R_j\) and
\(\E_U[H\ind_D]\sim R_j\). To obtain \(p\sim R_j\), it would
be circular to assume that our original deletion works on this set.
Instead apply Proposition~\ref{external} to another family.

Choose fixed \(0<\theta'<\kappa\),
\(0<\kappa'<\min(\theta',(1-2\theta')/3)\), and \(b'\ge2\).
The new bands all lie below the old ones. Let their reciprocal
fraction be \(\gamma'>0\) and take their own \(K'\) from the
proposition. Upon successful deletion in the new family, the old
failure event \(D\) is fully visible in the new cofactor. Apply \eqref{success} for the new bands, with the indicator of
\(D\) as test. This compares the prime weight with \(\SG H\) on
old failures that are new successes, to error \(O(xL^{-6})\).

Joint failure implies fewer than \(K+K'\) singletons in the union.
Apply the proof of Lemma~\ref{penalty} and the ensuing failure bound
to that union. The proof uses only disjointness, total reciprocal
sum \((\gamma+\gamma')y+O(1)\), a bounded reciprocal sum per band
and the size bounds on the primes. In the ratio estimate we can use
\(\max(b,b')\) for the band parameter. Consequently the joint failure
mass under either weight is \(O(\lambda^k M_k)\) for any fixed
\[
                       1-\gamma-\gamma'<\lambda<1-\gamma ,
\]
taking the intermediate rate in Lemma~\ref{penalty} strictly smaller
than \(\lambda\). This allows the polynomial loss in \(k\).
Here \(k=o(y)\) meets any resulting fixed positive cutoff ratio.

Since \(R_j\ge(1-\gamma)^j=L^{-o(1)}\), both errors are
\(o(R_j M_k)\). Higher prime powers are negligible on this scale too.
Removing the logarithmic weight costs relative \(O(1/L)\). Dividing
by \eqref{unifcount} proves
\begin{equation}\label{both}
                      p\sim u\sim R_j .
\end{equation}
In particular both failure probabilities have \(k\)-th root tending
to \(1-\gamma\). The lower bound follows from the same inequality
for \(R_j\), and the upper bound follows by repeating the penalty
argument for any fixed rate above \(1-\gamma\), keeping the rule fixed.

\subsection{When can we ignore collisions?}

Two factors in the same band are both ineligible for deletion.
To measure the effect, put \(N=B_x\) and \(q=1-\gamma\).
For \(0\le t<K\) with \(t\le j\), the probability of exactly \(t\) singleton boxes is
\begin{equation}\label{boxes}
 j!\binom Nt\left(\frac{\gamma}{N}\right)^t
 [z^{j-t}]\,e^{qz}F_t(z),\qquad
 F_t(z)=\left(e^{\gamma z/N}-\gamma z/N\right)^{N-t}.
\end{equation}
Choose the singleton boxes. Each other box receives zero balls or at least
two, which accounts for the missing linear term. The outside category
allows any count.

Compare \eqref{boxes} with the probability that exactly \(t\) balls land
inside, regardless of collisions. Put \(n=j-t\) and
write \((n)_a=n!/(n-a)!\). Dividing by \(\binom jt\gamma^t q^n\)
gives the ratio
\[
 \frac{(N)_t}{N^t}
 \sum_{a=0}^n [z^a]F_t(z)\,\frac{(n)_a}{q^a}.
\]
The sum lies between \(1\) and \(F_t(n/q)\) by positivity and
\((n)_a\le n^a\). For \(j\le y^{1/3}\) the upper bound is
\(\exp(O(j^2/N))\), while \((N)_t/N^t=1+O_K(1/N)\).
Summing over \(t<K\) gives \(R_j=B_j^*(1+O_K((j+1)^2/y))\) in
this range. For \(j>y^{1/3}\) both probabilities are \(o(\alpha)\)
by \eqref{both}, the failure bounds and \(B_j^*\le R_j\). Hence
\begin{equation}\label{binom}
                  R_j=B_j^*+o(B_j^*+\alpha).
\end{equation}

For failure alone the binomial estimate can be off by a constant factor.
If \(j/\sqrt N\to v\in(0,\infty)\), then
\[
       \frac{R_j}{B_j^*}\longrightarrow e^\lambda,\qquad
       \lambda=\frac{v^2}{2}\left(\frac{\gamma}{q}\right)^2 .
\]
Indeed \(\log(e^w-w)=w^2/2+O(w^3)\) at \(w=\gamma n/(Nq)\)
gives \(F_t(n/q)\to e^\lambda\). For a matching lower bound,
let exactly \(h\) of the remaining boxes receive two balls each
and leave the others empty. For each fixed \(h\ge0\) this contributes
\[
 \binom{N-t}{h}\left(\frac{\gamma^2}{2N^2}\right)^h
       \frac{(n)_{2h}}{q^{2h}}\longrightarrow\frac{\lambda^h}{h!}
\]
to the sum in the ratio. Sum first over \(0\le h\le h_0\), then let
\(h_0\to\infty\). Since the prefactor tends to one, the same limit
holds for each of the finitely many \(t<K\), hence for the ratio of
the two tails. By \eqref{both} it also holds for the failure probability
in either sample divided by \(B_j^*\).

\subsection{What the successful cofactor reveals}

Write \(U_G,P_G\) for the input laws conditioned on success. On the
space of reports, \(P_G\) differs in total variation by \(O(1/L)\)
from the law obtained by reweighting \(U_G\) by
\(H/\E_{U_G}H\) and then reporting. Indeed \eqref{success} allows
every bounded test on successful reports. The masses are of order
\(M_k\) before removing log weights, by \eqref{ordinarycount},
\eqref{unifcount} and the failure bounds. Removing higher powers
and replacing the prime logarithms by \(L\) therefore cost
\(O(1/L)=o(\alpha)\) after normalization. Using the full error
in \eqref{transfer} here would not suffice.

For a fixed prime \(\ell\) we have
\begin{equation}\label{smallfactor}
 U_G(\ell\mid m)\sim r_\ell\alpha,\qquad
 U_G(\ell q\mid m)=O_{\ell,q}(\alpha^2)
                  \quad(q\text{ a different fixed prime}).
\end{equation}
To see the first assertion under \(U\), split off \(\ell^e\parallel m\).
At fixed \(e\), Lemma~\ref{ordinary} applied on the smaller dyad
gives relative mass asymptotic to
\[
  \ell^{-e}\frac{j(j-1)\cdots(j-a+1)}{y^a},\qquad
  a=\begin{cases}
        e&\text{for }\Omega,\\
        1&\text{for }\omega .
     \end{cases}
\]
Only \(e=1\) is allowed in the squarefree case. The coprimality
restriction on the remainder is harmless by the same proof as
Lemma~\ref{ordinary}, omitting a fixed local factor. For
\(\ell^e\le\sqrt x\) we have the uniform upper bound
\(O(\ell^{-e}\alpha^a)\), since the smaller logarithm is at least
\(L/2\) and the iterated logarithm only decreases. If \(a\ge k\)
there are no such remainders above \(\sqrt x\). Larger powers
of a fixed prime have negligible total mass. Summing gives
\(r_\ell\alpha\) to first order. For two fixed primes, truncate
both powers at \(x^{1/4}\) and use the same calculation with
count drop at least two. Lastly
\(U(D,\ell\mid m)\ll_\ell (k/y)R_j=o(\alpha)\), by subtracting
\eqref{rare} with and without exclusion of \(\ell\). This proves
\eqref{smallfactor}.

The depletion and excess of the unnormalized weight now satisfy
\begin{equation}\label{excess}
 \E_{U_G}(1-H)_+=A\alpha+o(\alpha),\qquad
 \E_{U_G}(H-1)_+=B\alpha+o(\alpha).
\end{equation}
The first identity counts integers sharing a prime with \(c\).
For the second, on integers coprime to \(c\) the excess dominates
\(\sum_{\ell\in S,\ \ell\mid m}1/(\ell-2)\) for any fixed finite
set \(S\) of primes not dividing \(dc\). Equation \eqref{smallfactor}
gives the lower bound on increasing \(S\).

For the upper bound telescope \(H_+-1\) over its prime factors.
For \(\ell^e\parallel m\), the corresponding term is at most
\(H_+(m/\ell^e)/(\ell-2)\). Drop the success restriction at a
cost of \(1/(1-u)\) in this upper bound. The preceding exact-power
calculation with weight \(H_+\) on the remainder gives the same
main terms and bounds for \(\ell^e\le\sqrt x\). For the uniform
upper bounds simply drop coprimality. After division by \(\alpha\)
the majorant \(O(\ell^{-e}/(\ell-2))\) is summable. Prime powers
above \(\sqrt x\) with \(e\ge2\) occur on \(O(x^{7/8})\) integers
by the estimate in Section~\ref{failsec} with threshold \(\sqrt x\).
Their entire excess is negligible since \(H_+(m)\ll L\).
Primes above \(\sqrt x\) contribute \(O(L/\sqrt x)\) per input.
Dominated convergence proves \eqref{excess}.

Put \(\mu=\E_{U_G}H=1+(B-A)\alpha+o(\alpha)\).
To see why the larger of the two constants survives, divide by this mean. The total variation distance between the reweighted and original successful input laws is
\[
 \frac{\E_{U_G}(H-\mu)_+}{\mu}
 \le\frac{\E_{U_G}(H-1)_++(1-\mu)_+}{\mu}
 =\Xi\alpha+o(\alpha).
\]
Here \(B+(A-B)_+=\max(A,B)\). Reporting can only decrease
the distance. Conversely, every fixed
prime is eventually visible in the cofactor. Testing for a common
factor with \(c\) attains \(A\alpha+o(\alpha)\).
To see the other lower bound, require coprimality to \(c\) and at
least one factor in the finite set \(S\) above. This event has
probability \(O_S(\alpha)\) under \(U_G\), so normalization changes
the excess there by only \(O_S(\alpha^2)\). The same sum used for
the lower bound in \eqref{excess} is supported on this event when
restricted to integers coprime to \(c\). Letting \(S\) increase
therefore gives lower limit at least \(B\) after division by
\(\alpha\). This proves the conditional distance with or without
the band indices.

For \(d=1,c=-2\), \(A=r_2\). In the multiplicity and squarefree
cases \(B<1/2\), since summing \(1/(\ell(\ell-2))\) over \emph{all}
odd integers \(\ell\ge3\) telescopes to \(1/2\). In the unrestricted
distinct case \(B<1\) by summing \(1/((\ell-1)(\ell-2))\) over all
integers from three onwards. Both inequalities are strict because
the prime sums omit terms. So \(A>B\) and \(\mu<1\) eventually.
In fact \(H/\mu\) is zero on even integers and exceeds one on
every odd integer. Parity therefore records the sign of the entire
change in the reweighted law, even after deletion. In the actual
prime comparison the conditional distance differs from the probability
of an even cofactor under \(U_G\) by only \(O(1/L)\).
The factor of two in the distinct-count version comes from
\(\sum_{e\ge1}2^{-e}=1\). Every positive exponent costs one
distinct prime, whereas only \(e=1\) contributes at first order
when counting with multiplicity.

\subsection{Putting the two losses together}

\begin{proof}[Completion of the proof of Theorem~\ref{optimal}]
Let \(U',P'\) be the two conditional report laws just compared.
For a successful match at \(z\), neither sample can supply more
mass than it puts at \(z\). Summing the smaller masses gives the
maximum success probability
\[
          \sum_z\min\{(1-u)U'(z),(1-p)P'(z)\},
\]
where \(z\) runs over successful reports. Attainability follows by lifting the matched masses to the inputs as in
Theorem~\ref{coupling}. Replacing \(p\) by \(u\) in this sum costs
at most \(|p-u|=o(u)\) by \eqref{both}. Consequently
\[
       \Delta=u+(1-u)\big(\Xi\alpha+o(\alpha)\big)+o(u)
                    \sim B_j^*+\Xi\alpha
\]
by \eqref{binom}. This argument counts two failures as a loss.
If the failure symbol were an ordinary match, the optimal loss
would instead be smaller by \(\min(u,p)\).
\end{proof}

For fixed \(K\) the binomial tail is asymptotic to
\((1-\gamma)^j (j\gamma/(1-\gamma))^{K-1}/(K-1)!\).
Thus the two terms in \eqref{sharp} are comparable when
\[
       -j\log(1-\gamma)=\log y+(K-2)\log\log y+O(1).
\]
When the left side falls below this window by a diverging amount,
the shortage of singleton bands dominates. When it exceeds the
window by a diverging amount, divisibility by small primes dominates.

\section{Verification and dependencies}
Our main theorems use the printed estimate in Proposition~\ref{external}.
Hughes reports a Lean verification under specified literature
hypotheses \cite[pp.~6--7]{hughes}. We have not replayed it.
A separate AI reviewer checked the mathematics and exposition of the
eight-page draft and the thirteen-page revision of 2 January 2027,
including Theorem~\ref{optimal} in the second review. The reviewer
proposed the matching formula for \(\Omega\) at shift two and supplied
the proof of the exact collision limit added after the second review.
The explanations were revised after review. This paper has
not been formally verified.

From the project directory or extracted archive, run
\texttt{python3 checks/check.py} for the deletion equivalence and
local factors, and \texttt{python3 checks/matching.py} for the
occupancy probabilities and matching identities in Section~\ref{matching}.
These finite checks do not test an asymptotic estimate.

\end{document}